\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,booktabs}
\usepackage[hmargin=1.02in,vmargin=0.92in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,justification=justified,singlelinecheck=false,labelsep=period,skip=5pt]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={What one column and a broadened Green matrix can reveal about Hall phases},pdfauthor={Mark Gladden - Astra models},pdfsubject={Mathematical physics},pdfkeywords={interacting Hall insulator; electron Green function; fermionic locality; spectral flow; quantum instruments}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ii}{\mathrm i}
\newcommand{\Z}{\mathbb Z}

\newcommand{\im}{\operatorname{Im}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\dd}{\mathrm d}
\title{What one column and a broadened Green matrix\\can reveal about Hall phases}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can two different integer Hall phases still look alike to a spectrometer after their Hamiltonians are perturbed independently? For a specified pair of dressed free-fermion insulators, weak number-conserving perturbations of fixed range preserve the ground-state Chern numbers zero and one. As the common upper bound on the two perturbation strengths tends to zero, the complete ground-state electron Green matrices approach each other in operator norm at every fixed positive broadening. This convergence is uniform in volume on zero-twist tori with odd horizontal period. No translation symmetry of the perturbations is assumed. The estimate controls both row and column sums of the real-time anticommutator. A different statement holds exactly at the unperturbed models: every finite adaptive experiment confined to one fixed vertical column has identical joint outcome probabilities in the corresponding ground or Gibbs states. The column identity passes to the bulk for finite-time, finitely supported experiments. Neither exact Green equality under independent perturbations nor equality for a moving probe is asserted.
\end{abstract}

\section{Which experiment is allowed?}
Suppose a spectrometer could address an arbitrary normalized linear combination of the electron orbitals in a sample, including all auxiliary orbitals. Comparing its data one matrix entry at a time would miss a possible coherent accumulation of small errors. For instance, the $N$-by-$N$ matrix with every entry equal to $b>0$ has norm $Nb$. A robustness statement about the whole spectrometer must control an operator norm independently of the sample area.

There is a complementary question for a probe that can perform far more than spectroscopy, but cannot move horizontally. It can quench an entire vertical column, record an outcome and choose a second operation using that outcome. Does such a probe necessarily see the difference between a zero-Hall and a unit-Hall sample? We give a negative answer at the exact models, independently of the finite-resolution estimate for their perturbed neighborhoods.

Orthogonal metals separate electron spectroscopy from transport \cite{nms}. An exactly solvable fractionalized insulator exhibits ultralocal electron propagation and topological transport \cite{bollmann}. Occupation-dependent onsite phase dressing also occurs in the one-dimensional spectral construction of Penc and Shastry \cite{penc}. The construction of integer Hall phases with identical \emph{complete} electron Green functions is itself prior work \cite{twins}. Here we use an explicit horizontal-winding variant of that construction. Our results concern the response to independent perturbations and the process on a fixed column, not the construction of passive twins. The distinction is between quantifiers: we bound the discrepancy for \emph{every} pair of perturbations in the two neighborhoods, not just for perturbations paired by a symmetry. This upper bound does not establish that a given pair has a nonzero discrepancy or specify the precision needed to resolve it. If the matrices differ, sufficiently accurate data can in principle distinguish them.

Section~\ref{sec:model} fixes the physical coordinates, orbitals and normalization. Section~\ref{sec:col} establishes the column equivalence and identifies the zero-twist reference Green matrices. Section~\ref{sec:matrix} proves a continuity estimate for a general uniformly gapped path. Section~\ref{sec:hall} checks the gap hypothesis for the stated pair and derives the resolution-dependent conclusion. We finish by distinguishing the numerical controls from the theorems.

\section{The horizontal-winding representative}\label{sec:model}
Write $\Lambda=\Z/L_x\Z\times\Z/L_y\Z$ with its periodic nearest-neighbor distance. A layer has two active orbitals per cell. Give each active orbital $i$ three canonical modes $(f_i,a_i,b_i)$, all of charge one at its physical cell. The free active band and auxiliary dimers are
\begin{align}
 h_n(k)&=\sin(nk_x)\sigma_x+\sin(k_y)\sigma_y
          +[-1+\cos(nk_x)+\cos(k_y)]\sigma_z,\label{eq:h}\\
 D&=-M\sum_i(a_i^\dagger b_i+b_i^\dagger a_i),\qquad M=1.3.
\end{align}
Let $H(n)=W[\dd\Gamma(h_n)+D]W^*$ with
$W=\prod_i\exp(\ii\pi n_{f_i}n_{a_i})$. There is \emph{no} penalty on the auxiliary dimer charge. In common, fixed layer labels set
\begin{equation}\label{eq:stack}
 K_0=H(1)\boxplus H(-1),\qquad K_1=H(-2)\boxplus H(1).
\end{equation}
Here $\boxplus$ adds commuting Hamiltonians on independent fermionic layers, not a direct sum of disjoint many-body sectors. Each sample has twelve modes per cell. With the Chern convention in which the lower band of $h_1$ has number $-1$, the lower band of $h_n$ has number $-n$ by the degree of the horizontal momentum covering. For $n=1$ the normalized Bloch vector has a single positively oriented preimage of the north pole at $k=(0,0)$, giving that sign for the lower band. The energy magnitude satisfies
\[
 E_n(k)^2=1+2(1-\cos(nk_x))(1-\cos k_y)\ge1 .
\]
The free grand-canonical ground state at chemical potential zero fills all negative one-particle energies, including the bonding dimer modes. Its gap is at least one at every physical flat twist. The onsite, charge-preserving $W$ is twist independent. Thus the filled-band Chern numbers add to $0$ and $1$ for \eqref{eq:stack}. For the finite torus this is the Chern number of the ground line over boundary twists: the occupied Slater determinant curvature sums the occupied band curvatures on the shifted momentum grid, whose shifted cells tile the Brillouin zone once. The dimers contribute no curvature. We measure energies and times in units of this common gap lower bound and its inverse.

The related stacked model in \cite{twins} winds the other momentum coordinate, uses a different signed layer convention and permits an auxiliary charge penalty. We use neither an identification of its displayed Hamiltonians with \eqref{eq:stack} nor gap stability against arbitrary interactions at a nonzero penalty. Dressing an active hopping term can involve six fermion factors.

\section{An instrument confined to one column}\label{sec:col}
\begin{theorem}[Fixed-column process]\label{th:column}
At zero boundary twist, let $L_x$ be odd and fix $S=\{x_0\}\times\Z/L_y\Z$. In the systems \eqref{eq:stack} every finite protocol using instruments, readouts and bounded time-dependent controls supported on $S$ has identical joint outcome probabilities for the two zero-chemical-potential ground states, or for Gibbs states at common inverse temperature and chemical potential. More generally this holds for initial joint states related by the unitary in the proof, acting trivially on the reference. One may use an external reference and adapt to the recorded outcomes.
\end{theorem}
Here an instrument on $S$ has branch Kraus operators in the algebra generated by the modes on $S$, together with any external reference; support of an outcome's probability operator alone does not suffice. The Hamiltonian controls and readouts act on the same resources throughout a run.

\begin{proof}
For $q$ a unit modulo $L_x$, permute the modes of a whole layer by the affine map
\[
 (x,y,\alpha,u)\longmapsto (x_0+q(x-x_0),y,\alpha,u),
 \qquad u\in\{f,a,b\}.
\]
Its second quantization $P_q$ is even and number conserving. It sends horizontal hopping displacements $m$ to $qm$, leaves vertical displacements alone, and preserves $D$ and $W$. Hence $P_qH(m)P_q^*=H(qm)$ at zero twist. In layer one use $q=-2$, in layer two use $q=-1$. Their commuting product $U$ takes $K_0$ to $K_1$ and fixes each generator $c_i,c_i^\dagger$ on $S$ pointwise, including its mode label. Second quantization here incorporates the fermionic permutation signs.

Figure~\ref{fig:column}A shows the first-layer relabeling on a small torus.
Take corresponding initial joint states $\rho_1=(U\otimes I)\rho_0(U\otimes I)^*$. The probability of a branch is a sum of terms $\tr(B\rho_0 B^*)$, where $B$ is an ordered product of propagators and supported Kraus operators. Each supported Kraus operator commutes with $U\otimes I$. The controlled propagators in the two samples are conjugate by $U\otimes I$, since each column control is fixed at each time. Thus the product in the other sample is $(U\otimes I)B(U\otimes I)^*$ and the trace is unchanged. This argument is the sufficient unitary-equivalence direction of input--output identification (cf.\ \cite{ident}); no converse is needed. Equality holds branch by branch, including controls selected from earlier outcomes. Charge conservation of $U$ gives the claim about Gibbs states of $K_a-\mu N$.
\end{proof}
For the unperturbed ground states at $\mu=0$ and finite-temperature Gibbs states, the identity passes to the bulk along odd-$L_x$ tori with both periods tending to infinity. Here the duration and finite set of addressed cells are held fixed. The unperturbed local ground and thermal expectations converge by the free-band momentum sums, Wick's rule and the onsite dressing. Finite-range local evolution of each local operator converges by the Lieb--Robinson bound \cite{nsy}; a bounded locally supported control on a finite interval preserves this limit by a norm-convergent interaction-picture expansion. Applying these limits to each branch gives the bulk version. This is not a permutation proof on $\Z$: multiplication by $-2$ is not surjective there. Nor does the finite $U$ identify physical twists. A bond crossing between columns does not belong to the probe algebra. Different experiments can select different columns, but retaining a memory while moving to another column in the same experiment is not allowed.

\begin{figure}[!ht]
\centering\includegraphics[width=.96\linewidth]{figures/fixed-column.pdf}
\caption{\textbf{What the relabeling fixes.} A: at each of seven physical columns, the digit identifies the source column before (top) and after (bottom) the first-layer permutation $x\mapsto-2x\pmod 7$. Each dot is a cell; all cells in column zero stay fixed. The second layer uses $x\mapsto-x$. Both maps apply at the unperturbed, zero-twist centers. B: largest absolute covariance-entry differences at three times after a column-local potential quench of the \emph{free ancestors} $h_1,h_{-2}$, restricted to column zero or over the full sample. The finite check illustrates the permutation; the instrument theorem follows from the intertwiner, not from the three samples.}\label{fig:column}
\end{figure}

\paragraph{Reference identity for the passive data.}
Write $F_{ij}(t)=\langle\{\tau^t(c_i),c_j^\dagger\}\rangle$, where $\tau^t$ is Heisenberg evolution. If the two sites share a column, choose that column as $S$; its intertwiner fixes both generators and conjugates their dynamics and the ground states. The choice of intertwiner can differ from one pair of labels to another. Between distinct columns $F_{ij}=0$ in each unperturbed ground state. To see this, undo $W$. The physical $f_i$ becomes $(1-2n_{a_i})f_i$, $a_i$ becomes $(1-2n_{f_i})a_i$, and $b_i$ stays bare. With an auxiliary electron on either end the separate dimer charge selection rule forces the cross-column correlator to vanish. With two active electrons the distinct independent dimers each contribute a single parity mean $\langle1-2n_a\rangle=0$, also true at any individual time in the dimer ground state. These arguments apply to both operator orders. Thus the entire labeled matrices $F(t)$ coincide, which suffices for the zero-temperature Green comparison below. No omission of the generally nonzero same-dimer $a,b$ coherence is needed.

\section{Continuity in the full one-electron norm}\label{sec:matrix}
On a rectangular $d$-torus with boundedly many modes $m$ in a cell, consider an even finite-range interaction and the path $H_s=H_0+sV$, $0\le s\le1$. Assume uniformly bounded ranges and local interaction strengths along the path, and that every $H_s$ has a unique ground state $\omega_s$ with a common positive gap $\gamma$. Write
\begin{equation}\label{eq:local}
 V=\sum_X V_X,\qquad \eps=\sup_x\sum_{X\ni x}\norm{V_X},\qquad
 \operatorname{diam}(X)\le R .
\end{equation}
All $V_X$ are even and self-adjoint. Use a fixed energy unit so $\eps$ is dimensionless. Write $G_s(z)$ for the ordinary ground-state electron Green matrix (annihilator/creator block, not a doubled Nambu matrix). Its upper-half-plane transform is given below; the lower-half-plane value is $G_s(\bar z)^*$ for $\im z<0$. Cell distance between labels is denoted by $d(i,j)$.

\begin{proposition}[Uniform modulus]\label{prop:bound}
For $0<\eps\le e^{-1}$ and $\eta>0$,
\begin{equation}\label{eq:bound}
 \sup_{|\im z|\ge\eta}\norm{G_1(z)-G_0(z)}_{2\to2}
 \le A\eps[1+\log(1/\eps)]^d I_{2d+1}(\eta),\quad
 I_p(\eta)=\int_0^\infty e^{-\eta t}(1+t)^p\,\dd t .
\end{equation}
The constant depends on $d,m$, range, the local interaction bounds and the gap, not on volume, $\eps$, the detailed perturbation or $\operatorname{Re}z$.
\end{proposition}

\paragraph{Local response.}
Polynomial light-cone bounds for the stability of local observables already appear in Trivedi, Franco Rubio and Cirac \cite{trivedi}. A local-observable estimate must still be supplemented by summability to compare the full matrix in the operator norm. The fermionic Lieb--Robinson bounds \cite[Theorem~3.1]{nsy} give a graded commutator estimate with spatial kernel $C\exp(v|t|-\mu r)$ for finite-range interactions. An even entry of the commutator makes this an ordinary commutator regardless of the parity of the other entry. Let $A_S$ be supported on a set of cells $S$. Applying the estimate to each $V_X$, and also using the trivial commutator bound, gives
\begin{equation}\label{eq:count}
 \sum_X\norm{[\tau_s^u(V_X),A_S]}
 \le C\eps\,|S|\norm{A_S}(1+|u|)^d .
\end{equation}
Indeed, for a pair $X,S$ the smaller bound is controlled by $C\norm{V_X}\norm{A_S}$ times the sum over $x\in X$, $y\in S$ of $\min(1,C e^{v|u|-\mu d(x,y)})$. This follows by taking the minimum of one with the sum first. Summing $X$ at fixed $x$ costs at most $\eps$. For each $y$ the sum over cells $x$ inside a ball of radius $O(1+|u|)$ costs $O((1+|u|)^d)$; the exponential tail costs no more. Rectangular periodic Manhattan shells have size $O((1+r)^{d-1})$ uniformly in the periods, by choosing a minimum-length displacement for each site. No connectedness of $S$ was used.

The exact spectral flow \cite[Sec.~6, (6.7)--(6.9)]{nsy} has generator $D_s=\int W_\gamma(u)\tau_s^u(V)\,\dd u$ up to the harmless generator-sign convention. The real-time filter has integrable polynomial moments of all orders. The derivative of a ground expectation is given, up to sign, by $\ii\omega_s([D_s,A_S])$. Integrating \eqref{eq:count} in $u$ and then $s$ gives
\begin{equation}\label{eq:state}
 |(\omega_1-\omega_0)(A_S)|\le C_\gamma\eps |S|\norm{A_S}.
\end{equation}
This compares expectations on a local algebra, not the trace distance of the entire ground states. An exponential tail for an exact spectral-flow filter is not assumed.

\paragraph{Real-time estimate for a single entry.}
Duhamel's identity for $\tau^t_1(c_i)-\tau^t_0(c_i)$ bounds its norm by the time integral of $\sum_X\norm{[V_X,\tau^u_0(c_i)]}$. By time translation in \eqref{eq:count} with a one-cell support this yields $C\eps(1+t)^{d+1}$ for $t\ge0$. There is also a state-change contribution, since the time-evolved operator in the anticommutator is not strictly local.

Specifically, split $F_{1,ij}-F_{0,ij}$ into $\omega_1(\{(\tau^t_1-\tau^t_0)(c_i),c_j^\dagger\})$ and $(\omega_1-\omega_0)(\{\tau^t_0(c_i),c_j^\dagger\})$. The first costs at most twice the dynamics bound. For the second take $r_t=\lceil wt\rceil+r_0$ with $\mu w>v+1$. Use the evolution of $c_i$ generated by terms wholly inside $B_i(r_t)$ as the first term $B_0$. For $\ell\ge1$ let $B_\ell$ be the difference between the truncated evolutions with radii $r_t+\ell$ and $r_t+\ell-1$. Their sum recovers $\tau_0^t(c_i)$. To bound the error of one truncation at radius $r$, note that only terms intersecting both the ball and its exterior can contribute to the boundary Duhamel formula: the remaining exterior terms are even and commute with the restricted evolution. Each boundary commutator has the restricted-Hamiltonian Lieb--Robinson estimate with distance at least $r-O(R_0)$, where $R_0$ bounds the original interaction range. Summing the bounded incident strength in a boundary layer gives truncation error at most $Ct(1+r)^d e^{vt-\mu r}$. Thus $\norm{B_0}\le1$ and $\norm{B_\ell}\le C e^{-a\ell}$ for $\ell\ge1$ with $a>0$, since the spare exponential in $t$ and half of that in $\ell$ absorb the polynomial. The construction uses actual odd fermionic observables and terminates on a finite torus.

Now $\{B_\ell,c_j^\dagger\}$ has support in $B_i(r_t+\ell)\cup\{j\}$ and norm at most $2\norm{B_\ell}$. Equation~\eqref{eq:state} gives the state-change estimate
\[
 |(\omega_1-\omega_0)(\{\tau_0^t(c_i),c_j^\dagger\})|
 \le C\eps\sum_{\ell\ge0}(1+t+\ell)^d e^{-a\ell}
 \le C'\eps(1+t)^d .
\]
With $F_{s,ij}(t)=\omega_s(\{\tau_s^t(c_i),c_j^\dagger\})$, the two contributions together give the first of two bounds:
\begin{equation}\label{eq:pair}
 |\Delta F_{ij}(t)|\le C\eps(1+t)^{d+1},\qquad
 |\Delta F_{ij}(t)|\le C e^{vt-\mu d(i,j)}.
\end{equation}
The second follows separately for each $s$ from graded locality of the anticommutator itself. We have not assumed decay of its particle and hole correlations separately.

\paragraph{Summing rows and columns.}
Cut each row at radius $r=\lceil(vt+\log(1/\eps))/\mu\rceil+r_0$. The inner sum is at most $C(1+r)^d\eps(1+t)^{d+1}$ by the first bound in \eqref{eq:pair}. The exterior costs $C\eps(1+r)^{d-1}$ by the second and the shell count. Figure~\ref{fig:shell} illustrates the split for a normalized envelope. There are at most $m$ mode labels per cell; the estimate also applies with $j$ fixed and $i$ summed. If $r$ exceeds the diameter there is simply no exterior. The Schur bound by the geometric mean of maximal absolute row and column sums therefore gives
\[
 \norm{\Delta F(t)}_{2\to2}\le
 C\eps[1+\log(1/\eps)]^d(1+t)^{2d+1}.
\]
\par
\begin{figure}[!ht]
\centering\includegraphics[width=.96\linewidth]{figures/shell-sum.pdf}
\caption{\textbf{Why a local estimate can be summed.} Normalized illustration of~\eqref{eq:pair}, not Green-function data: $d=2$, $t=1$, $\eps=0.01$ and $v=\mu=C=1$. A: take the smaller (dots) of the entrywise bound $\eps(1+t)^3$ and the locality bound $e^{t-r}$. B: multiply this envelope by the infinite square lattice's shell multiplicity, $1$ at the origin and $4r$ otherwise. The dashed line separates $r\le\lceil t+\log(1/\eps)\rceil=6$ from the exterior; it need not mark the crossing of the bounds. The sum includes the decaying tail beyond the plotted distances. This calculation does not calibrate the theorem's constants.}\label{fig:shell}
\end{figure}
\par\noindent For $\im z>0$ the zero-temperature Lehmann representation is equivalently
\[
 G_s(z)=-\ii\int_0^\infty e^{\ii zt}F_s(t)\,\dd t .
\]
Insertion of excitation eigenstates gives the particle and hole denominators with opposite signs of the excitation energy. Integrating the Schur bound proves \eqref{eq:bound}; the lower half-plane follows by adjunction. In particular no requirement $\eta>v$ enters the argument. In the Lehmann sum the positive- and negative-frequency residues are positive semidefinite Gram matrices (the hole matrix uses reversed indices). They sum to the identity by the CAR. Thus the matrix measure has a resolvent dilation with an isometric embedding and $\norm{G_s(z)}\le1/|\im z|$. Consequently $2/\eta$ is always an alternative cap on \eqref{eq:bound}. \hfill$\square$

\section{Independent perturbations of the Hall pair}\label{sec:hall}
\begin{theorem}\label{th:twins}
Fix the perturbation range. There exists $\eps_*>0$, independent of volume, such that any two independently chosen self-adjoint, number-conserving local perturbations $V_0,V_1$ of strengths at most $0<\eps\le\min(\eps_*,e^{-1})$ in \eqref{eq:local} have the following properties. The physically twisted families $K_a+sV_a$ remain uniquely gapped for $0\le s\le1$ on tori larger than the support scale, with Hall integers $a=0,1$. On these tori with odd $L_x$ and at zero twist,
\begin{equation}\label{eq:twin}
 \sup_{|\im z|\ge\eta}\norm{G_{K_1+V_1}(z)-G_{K_0+V_0}(z)}_{2\to2}
 \le 2A\eps[1+\log(1/\eps)]^2 I_5(\eta),\qquad \eta>0 .
\end{equation}
The Hall integer here means the first Chern number of the ground line over physical charge twists, not its value at one twist. The Green comparison, in contrast, is made at zero twist only. The matrices include every canonical mode in both layers in fixed physical labels; no translation symmetry is required.
\end{theorem}
\begin{proof}
Undo the onsite dressing of both layers. It maps every perturbation term to one of the same support and norm, and maps the center to a gapped free fermion Hamiltonian. Number-conserving terms may be chosen individually by averaging each original term over total charge rotations, which does not increase the incident norm. Either nonuniform potentials or interactions coupling layers or active and auxiliary modes are allowed.

Gap stability is an input, not a consequence of the Green comparison. A related weak-coupling result based on imaginary-time correlations is due to De Roeck and Salmhofer \cite{drs}. Apply free-fermion gap stability \cite[Corollary~1]{hastings}, \cite[Assumptions 2.1, 2.3 and Theorem 2.4]{koma}. To see the norm matching, replacing each cell by its fixed number of orbital sites changes local geometry by a constant only. The single-particle gap at zero Fermi energy is uniform, as are the finite-range hopping bounds. A perturbation support has at most $m|B(R)|$ orbital sites; hence the weight $K_h^{|X|}$ in Koma's pair-incidence condition is bounded by a fixed constant. The sum of norms of terms containing two given sites is bounded by \eqref{eq:local} and vanishes beyond a uniform distance. This supplies the required exponential pair bound uniformly for the interaction divided by $\eps$. Uniform gap and hopping bounds also control the spatial decay of the free Fermi projection that enters $K_h$.

Use the fixed physical cell coordinates to couple every term to a flat boundary twist. Take the periods large enough that each support lies in a contractible coordinate patch with a common lift (e.g. each period greater than four times the largest interaction range plus four). In the patch a flat gauge field acts on a neutral term by conjugation with site-dependent charge rotations, preserving its norm. Different local lifts differ by a constant on the chosen patch, which does not affect a neutral term. The dressing commutes with these local rotations. At all flat twists the free-band gap remains at least one and the same uniform microscopic bounds apply. Gap stability thus holds throughout each interpolating family with a common threshold. Continuity of the isolated ground projections keeps the Chern number constant along $s$.

Finally apply Proposition~\ref{prop:bound} to each path at zero twist, using $\eps$ as a common upper bound in the proof, including the choice of splitting radius. The unperturbed matrices coincide by Section~\ref{sec:col}, so the triangle inequality gives \eqref{eq:twin}.
\end{proof}

Explicitly,
\[
 I_5(\eta)=\eta^{-1}+5\eta^{-2}+20\eta^{-3}+60\eta^{-4}
                  +120\eta^{-5}+120\eta^{-6}.
\]
For each fixed broadening and discrepancy tolerance this gives a nonzero neighborhood of either center, independently of volume. The constants are not calibrated and the bound deteriorates as $\eta\downarrow0$. Positive broadening alone is not measurement error. Two unequal matrices can be resolved if their values are known accurately enough; the ambiguity here is relative to a prescribed nonzero error tolerance, not loss of injectivity of the exact transform. No optimal modulus or calibrated tolerance is implied. For consistent interactions with a local thermodynamic limit of the states and dynamics, the same estimate holds for the limiting matrix: first test on finitely supported vectors, use bounded convergence in the damped integral for each entry, then use density and the uniform norm bound. Operator-norm convergence of the matrices on successively larger tori is not required.

\section{Controls and their limits}
\paragraph{Does finite resolution mean exact equality?}
A deliberately smaller check uses just \emph{one} layer per sample with windings $1$ and $-1$ on a twisted $2\times1$ torus. Each sample has twelve modes and Fock dimension $4096$. This is not the stack \eqref{eq:stack} or a Hall calculation. At twists $(0.73,1.11)$ all 144 Green entries were computed by addition and removal sector resolvents at $0.21+0.4\ii$, $1.7+0.2\ii$ and $-1.1+0.7\ii$. Two separately chosen perturbations include nonuniform potentials, active--auxiliary tunneling, complex hopping and density interactions. Neither conserves a representative dimer charge. Figure~\ref{fig:sign} gives the individual nonzero-strength discrepancies as well as the largest of the three matrix discrepancies and the smaller of the two grand-canonical gaps. The local strengths are certified upper bounds from sums of term norms. The nonzero discrepancies are diagnostics of an independently perturbed sign pair, not estimates of $A$ or $\eps_*$ for the theorem.

\begin{figure}[!ht]
\centering\includegraphics[width=.96\linewidth]{figures/sign-control.pdf}
\caption{\textbf{Two-cell, single-layer sign control, not the stacked Hall pair.} A: operator norm of the $12\times12$ Green-matrix difference for one layer of winding $1$ versus one of winding $-1$ on a twisted $2\times1$ torus. Each symbol denotes one complex frequency; both axes are logarithmic and no fit is made. B: at each strength, the largest of the three sampled norms and the smaller grand-canonical gap of the two samples. The baseline lies below the plotted scale. These maxima are not frequency suprema.}\label{fig:sign}
\end{figure}

\begin{samepage}
\paragraph{Which spatial restriction matters?}
The $7\times3$ free-ancestor test in Figure~\ref{fig:column}B compares $h_1$ with $h_{-2}$ after a column-supported potential quench. At times $0.17$, $1.1$ and $3.4$, restricted covariance entries agree to $1.5\times10^{-15}$, whereas the largest whole-sample entry differences range from $0.1923$ to $0.2054$. This checks the finite permutation mechanism, not arbitrary interactions or all instruments computationally.
\end{samepage}

For a contrasting bulk observable take active densities on the same sublattice in adjacent horizontal cells of layer one. Dressing leaves the densities unchanged. At distinct sites their connected correlation is $-|P_-(i,j)|^2$ by Wick's rule for the occupied-band projector. For $n=-2$, the two horizontal parity classes decouple on the infinite lattice, so the adjacent covariance vanishes exactly. Odd tori do not have this exact disconnection. For $n=1$, a $201\times201$ uniform momentum quadrature for the first sublattice estimates the real part of the corresponding projector entry as $-0.11674754$ and the connected correlation as $-0.01362999$. No error enclosure is imposed on this quadrature. The contrast it suggests is numerical, not a proved nonzero bulk lower bound or an exact two-column threshold.

The two main statements use different resources. At fixed broadening one may compare every mode pair even after independent perturbations, at the price of an error. At the unperturbed centers one may compare every controlled history exactly, at the price of keeping it on one vertical column. Neither statement equates a Hall-current measurement or flux insertion in the two samples.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\clearpage
\section*{Relation to earlier results}
The active bands in Section~\ref{sec:model} are of Qi--Wu--Zhang type \cite{qwz}. The covering map multiplies the band Chern number by its degree \cite[Cor.~2.1]{kmwk}; the two boundary twists give the many-body invariant of Niu, Thouless and Wu \cite{ntw}. The finite, zero-twist relabeling uses a different fact: multiplication by a unit modulo the period gives an isomorphism of the corresponding circulants \cite[Sec.~2]{mkp}. It fixes the chosen column but need not identify the physical twist families. Burgarth and Yuasa give the sufficient input--output equivalence under conjugation \cite{ident}; Pollock et al. write the multitime composition of interventions and propagators \cite[Eq.~(2)]{pollock}. The Hall example uses these facts, not a converse identification theorem.

Parameswaran and Gopalakrishnan give a spin--fermion model with an onsite spin factor in the physical electron \cite[Eqs.~(1)--(2)]{pg}. Zhao et al. show that a Green-function invariant can vary while the Hall conductance is fixed \cite{zhao}; this concerns one functional, not equality of complete Green matrices. The passive starting point for our all-charged pair remains the companion \cite{twins}.

Wang and Hazzard bound unequal-time fermionic anticommutators for a single dynamics \cite[Eq.~(82)]{wh}. Teufel and Wessel study locality of the spectral-flow generator for long-range fermionic interactions \cite{tw}. De Roeck and Salmhofer also compare truncated Euclidean correlations at weak coupling about a free reference, with a global coefficient norm at one endpoint and a local one at the other \cite[Thm.~2, Eq.~(25)]{drs}. Applying that inequality at equal Euclidean time to free-evolved dressed fields to isolate the change of state at these centers is a deduction, not their stated theorem. Their inequality does not by analytic continuation alone give the full retarded-matrix estimate uniformly in real frequency.

\end{document}